%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\allowdisplaybreaks
\usepackage{enumitem,booktabs,array,needspace}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[dvipsnames]{xcolor}
\definecolor{DarkRed}{rgb}{.49,.10,.12}
\definecolor{DarkBlue}{rgb}{.06,.19,.43}
\definecolor{CiteGreen}{rgb}{.05,.32,.23}
\usepackage[colorlinks,linkcolor=DarkRed,citecolor=CiteGreen,urlcolor=DarkBlue,
hypertexnames=false,bookmarksopen,bookmarksnumbered,pdfauthor={Kun He and Wenjie Jian},
pdftitle={Ray class fields from one absolute value},
pdfsubject={Stark derivatives and the elliptic gamma function}]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\usepackage{thmtools,thm-restate}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=3pt}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fb}{\mathfrak b}
\newcommand{\ff}{\mathfrak f}
\newcommand{\fq}{\mathfrak q}
\newcommand{\fm}{\mathfrak m}
\newcommand{\fp}{\mathfrak p}
\newcommand{\N}{\mathrm N}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Ubar}{\overline U}
\newcommand{\Gk}{\Gamma_k}
\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\Cone}{Cone}
\DeclareMathOperator{\fib}{fib}
\DeclareMathOperator{\Cl}{Cl}
\newcommand{\zder}[1]{\zeta_{\ff}'(#1,0)}

\title{Ray class fields from one absolute value\\[3pt]
\large Stark derivatives and the elliptic gamma function}
\author{Kun He\thanks{Renmin University of China. \href{mailto:hekun2023@ruc.edu.cn}{\texttt{hekun2023@ruc.edu.cn}}.}
\and Wenjie Jian\thanks{Beijing Institute of Technology. \href{mailto:1120233310@bit.edu.cn}{\texttt{1120233310@bit.edu.cn}}.}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Fix a nonreal embedding of a number field $k$ with one complex place and $r$ real places.
We construct a cofinal family of narrow ray class fields from one positive real value per modulus and at most $\max(0,r-1)$ fixed square roots.
The input is an exponential of a single partial zeta derivative.
We use OpenAI's signed Artin value theorem to realize it as $X=Y\overline Y$ for a unit $Y$ with prescribed logarithms.
An inertia generator $\iota$ at a carefully chosen prime moves $Y$ and fixes $\overline Y$.
The quotient $X/\iota(X)$ generates, even over $\Q$, the largest subfield $K$ on which all real conjugations agree, and $\Q(X)=(K\overline K)\cap\R$.
For a complex cubic field, the squared modulus of one suitably smoothed elliptic gamma value of Bergeron, Charollois and Garc\'ia suffices.
We give a terminating recognition procedure and a noncyclotomic example proved separately by the class number formula.
\end{abstract}

\section{Introduction}

A complex absolute value can be a poor substitute for a class field generator.
Suppose a unit $Y$ generates an abelian extension of a number field $k\subset\C$.
Knowing $Y\overline Y$ leaves its argument undetermined.
There is a second difficulty. For a nonreal embedding of $k$, complex conjugation need not preserve the field containing $Y$.
Even the field obtained by adjoining $Y\overline Y$ to $k$ can fail to be normal over $k$.

This problem occurs in the rank-one Stark approach to explicit class field theory.
For a field with one complex place, Dasgupta \cite[Theorem~1.5 and the discussion following its proof]{Das} describes how the conjectural Stark units in a family of extensions, together with square roots accounting for real signs, generate the maximal abelian extension.
The analytic formulas specify absolute values.
For complex cubic fields there is a particularly concrete source of such values.
The limit formula of Bergeron, Charollois and Garc\'ia \cite[Theorem~3.2]{BCG} expresses a smoothed partial zeta derivative as the logarithm of a squared elliptic gamma modulus.
Their conjecture also prescribes the complex value and its Galois action.

We show that the absolute value alone carries enough information for field generation if we may enlarge the modulus.
Our construction produces a primitive element by dividing the input by one of its conjugates.
We first state the construction and then explain how to select this conjugate using only the field already in hand.

\subsection{The fields and the input}

Fix a nonreal embedding of a field $k$ of signature $(r,1)$ and put $d=r+2$.
All fields are viewed in $\overline{\Q}\subset\C$.
Write $c$ for ordinary complex conjugation and $\overline K=cK$ for a conjugate field.
For a nonzero integral ideal $\ff$, let $H$ be the ray class field for $\ff$ and all real places.
Use arithmetic Frobenius to identify
\[
 G=\Cl^+_{\ff}(k)=\Gal(H/k),\qquad N=|G|.
\]
For $b\in G$, let $\zeta_\ff(b,s)$ sum $(\N\fb)^{-s}$ over nonzero integral ideals $\fb$ prime to $\ff$ in the class $b$, initially for $\Re s>1$.
Write $1$ for the identity class.
Let $c_i\in G$ be conjugation above the $i$th real place, with $c_i=1$ if it splits. Put
\[
 C=\langle c_i:1\le i\le r\rangle,\qquad
 C_0=\langle c_i c_j:1\le i,j\le r\rangle,\qquad K=H^{C_0}.
\]
Empty generating sets give the trivial group.
Thus $K$ is the largest intermediate field on which the $c_i$ act identically.
For each $i$ fix $d_i\in k^\times$ negative at precisely the $i$th real place, using weak approximation.
Use the explicit integer
\begin{equation}\label{eq:W}
 W=W(dN),\qquad W(D)=\operatorname{lcm}\{m\ge 1:\varphi(m)\mid D\}.
\end{equation}
It is a multiple of the number of roots of unity in every field of degree $D$.
One can restrict to $m\le 2D^2$ since $\varphi(m)^2/m\ge 1/2$ by the prime-power formula.

\begin{theorem}\label{thm:main}
For every modulus of $k$ one can effectively choose a multiple with finite part $\ff$ and all real places, and a prime $\fq\mid\ff$ of local degree one, with the following properties.
The number
\begin{equation}\label{eq:X}
 X=\exp\bigl(-NW\zder{1}\bigr)
\end{equation}
is a positive algebraic unit. Put $E=k(X)$. Then
\begin{equation}\label{eq:fields}
 E=K\overline K,\qquad \Q(X)=(K\overline K)\cap\R,\qquad [E:\Q(X)]=2 .
\end{equation}
For any prime $\fp$ of $E$ over $\fq$, form the group of $k$-automorphisms of $E$ preserving $\fp$ and acting trivially on its residue field.
This is a nontrivial cyclic group independent of $\fp$.
For every generator $\iota$ of this group,
\begin{equation}\label{eq:A}
 A=\frac{X}{\iota(X)},\qquad \Q(A)=K,\qquad
 H=K(\sqrt{d_1},\dots,\sqrt{d_{\max(0,r-1)}}).
\end{equation}
The square roots are omitted for $r\le 1$. We have $[H:K]=2^{\max(0,r-1)}$.
All assertions hold with $X$ replaced by any positive integral power of $X$.
\end{theorem}

The integer $W$ is a convenient uniform bound on denominators.
There is a more flexible normalization.
Call a prime ideal $\fa$ a smoothing prime if $a=\N\fa$ is a rational prime with $a>dN+1$ and $a\nmid6\N\ff$.
Denote its ray class by $g_\fa$.

\begin{theorem}\label{thm:smooth}
For the same $\ff,\fq$ and every smoothing prime $\fa$, \Cref{thm:main} holds with input
\begin{equation}\label{eq:smooth}
 X_\fa=\exp\left(N\bigl(\zder{g_\fa}-a\zder{1}\bigr)\right).
\end{equation}
One can effectively choose $\fa$ with $g_\fa=1$ and $a\equiv 1\pmod{NW}$. For every such choice the assertions also hold for $X_\fa^{1/N}$.
\end{theorem}

\begin{corollary}\label{cor:gamma}
Let $k$ be a complex cubic field. After the enlargement above, let $\Gamma_{\fa,h}(\ff)$ be the smoothed elliptic gamma value of \cite[Definition~2.3]{BCG} for the identity ideal, with any admissible $h$.
For every smoothing prime one may take $X_\fa=|\Gamma_{\fa,h}(\ff)|^{2N}$.
For a smoothing prime satisfying the two extra conditions in \Cref{thm:smooth}, put $V=|\Gamma_{\fa,h}(\ff)|^2$.
Then
\[
 \Q(V)=(H\overline H)\cap\R,\qquad
 H=\Q\left(\frac{V}{\iota(V)}\right),
\]
where $\iota$ is computed inside $k(V)$ as in \Cref{thm:main}.
\end{corollary}

The extra conditions simply arrange $V=X^{(a-1)/(NW)}$.
No choice of a complex argument is involved.
For general $\fa$ our proof first takes the indicated power.
In either case a single squared modulus is sufficient as input.
We make no assertion that the complex gamma value lies in $H$.
The enlargement is part of the statement. An arbitrary abelian extension specified by a quotient of the original ray class group is recovered by taking a fixed field, as detailed in \Cref{sec:effective}.

\subsection{Proof strategy}

To see the mechanism, suppose $H/k$ is quadratic and a prime $\fq$ ramifies in $H$ but inertia at $\fq$ fixes $\overline H$.
If its nontrivial action on $H$ exchanges $u$ and $u^{-1}$, then on $V=u\bar u$ we obtain
\[
                     \frac{V}{\iota(V)}=u^2 .
\]
For $|u|\ne 1$ this already generates $H/k$.
The example in \Cref{sec:example} realizes this situation with $u=y^{-5}$ and $[k(V):k]=8$.
For a larger group there are three issues.

\paragraph{Separating the two factors.}
We choose a rational prime unramified in $k$ and allow ramification at just one prime $\fq$ above it, of local degree one.
Absolute inertia there fixes \emph{every} conjugate $gH$ for which $g$ does not fix $k$ pointwise.
This gives a quotient in $K$.
It also lets us compute its absolute stabilizer, and then the stabilizer of the product itself.
In this order the argument works before we know whether inertia even preserves $k(X)$.

\paragraph{Keeping enough characters.}
Quotienting by an inertia action kills part of the logarithmic vector.
In addition, omitting Euler factors can change a simple zero into a multiple zero.
We arrange that the characters odd at every real place and ramified at every finite prime in the modulus generate the full character group of $G/C_0$.
The proof counts two exceptional restrictions per prime in a coset of the character group.
It requires neither a cyclic ray class group nor independence of the local restrictions.

\paragraph{Obtaining a unit with a prescribed exponent.}
We use OpenAI's signed Artin value theorem \cite[Theorem~1.1]{ATCA} at zero, separately for each contributing character.
A local determinant calculation bounds the denominator by the dual of a group of roots of unity.
Fourier inversion then gives a unit $Y\in H$ satisfying $X=Y\overline Y$ and the corresponding identities at all translates.
The proof uses no integral compatibility between different characters.
The explicit exponent allows recognition from approximations using a degree bound and an a priori bound for every conjugate.

\subsection{Relation to earlier work}

The sign decomposition used here goes back to the method of Dasgupta and Kakde \cite[Lemma~2.5]{DK} for totally real fields and its extension by Dasgupta \cite[Lemmas~1.7--1.9]{Das} to one complex place.
In particular, the use of a faithful character to prove generation by a full unit in a cyclic extension is already in \cite[Lemma~1.7]{Das}.
Roset and Xu \cite[Theorem~1.7]{RX} use derivatives of $p$-adic zeta functions over totally real fields.
For imaginary quadratic fields, Jung, Koo and Shin \cite[Theorem~B]{JKS} give a construction using Weber values.
Our result concerns the precise field carried by one real absolute value, including the case of a nonnormal compositum.

Computations over complex cubic fields include Dasgupta's example \cite[Proposition~5.5.3]{thesis} and the family studied by Dummit, Tangedal and van Wamelen \cite[Theorem~1]{DTW}.
Gray \cite[Theorem~A]{Gray} and Zhang \cite[Proposition~5.3]{Zhang} study independence of the admissible parameter, with different hypotheses on the smoothing prime.
Zhang proves a unit comparison under the integral rank-one Stark conjecture \cite[Proposition~5.5]{Zhang} and obtains it for cyclotomic extensions under additional support hypotheses \cite[Corollary~D]{Zhang}.
His Corollary~3.13 gives generation by the Stark unit for totally imaginary cyclic cyclotomic extensions subject to a nonsplitting condition.
The prime $\fq$ in our construction forces different ramification at primes above the same rational prime, even in degree three.
In higher degrees we use partial zeta derivatives throughout. The higher elliptic gamma expressions of Morain \cite[Main Conjecture~11]{Morain} are a separate question.

Several recent preprints address more general special-value formulations.
Howe, Huffman, Kohlmeyer and Kruer \cite[Theorem~1]{HHKK} and Tang \cite[Theorem~1.1]{Tang} construct normal generators of signed ray class fields using, respectively, marked values of a meromorphic function and division values of an entire function.
Xu \cite[Theorem~A]{Xu} gives a description of maximal abelian extensions using a function of two variables.
Our question is how much of the class field survives in the absolute values supplied by the Stark regulator and the elliptic gamma limit formula.

\input{separation}
\input{values}
\input{computation}
\input{cubic}
\section{Further questions}\label{sec:questions}
The enlargement in \Cref{thm:main} ensures that a specified family of characters survives both truncation and the inertia quotient.
At a fixed level one can test the larger family described in \Cref{rem:smaller}.
It would be useful to bound the smallest admissible enlargement in terms of the field and the original modulus, and to replace the exhaustive recognition in \Cref{sec:effective} by an efficient certified procedure.

For the cubic construction, the argument gives an algebraic quotient and leaves the phase of the original elliptic gamma value undetermined.
Even in \Cref{prop:example}, bounding the difference from a proposed complex unit does not prove equality.
A formula for that phase would provide information beyond the field identities proved here.

\section*{Use of artificial intelligence}
AI systems contributed substantially to the mathematical arguments, literature searches, proof checks, numerical verification and writing of this paper.
The signed Artin value theorem is invoked from the preprint \cite{ATCA}.
The computations in the appendix check the example only.
The manuscript has not undergone independent human peer review or formal verification.

\bibliographystyle{alpha}
\bibliography{refs}
\clearpage
\appendix
\input{verification}
\end{document}

%% file: separation.tex
\section{Separation by inertia}\label{sec:separate}

We first give the field-theoretic argument without any special-value input.
For an abelian extension $H/k$ as above, write $I_v$ and $G_v$ for inertia and decomposition at a finite place $v$ of $k$.
The group $\Gk=\Gal(\overline{\Q}/k)$ acts on $H$ through $G$.

\subsection{An isolated prime}

Suppose that $p$ is a rational prime unramified in $k$, that $\fq\mid p$ satisfies $k_\fq=\Q_p$, and that $H/k$ is unramified at every other prime over $p$.
Choose an extension of $\fq$ to $\overline{\Q}$ and let $I$ be its absolute inertia group over $\Q$.
Since $k_\fq=\Q_p$, we have $I\subset\Gk$, with image $I_\fq$ in $G$.

\begin{lemma}\label{lem:inertia}
For every $g\in\Gal(\overline{\Q}/\Q)$ outside $\Gk$, the group $I$ fixes $gH$ pointwise.
\end{lemma}
\begin{proof}
Let $j:\overline{\Q}\hookrightarrow\overline{\Q}_p$ induce the chosen place.
The embeddings $jg|_k$ and $j|_k$ are distinct.
Exactly one embedding of $k$ into $\overline{\Q}_p$ induces $\fq$, since the local degree is one.
Consequently $jg|_k$ induces a different prime above $p$.
Both steps of the local tower for $jgH$ over $\Q_p$ are unramified.
The image $jgH$ therefore lies in the maximal unramified extension of $\Q_p$.
\end{proof}

Here and below the inertia group of a local extension means the kernel of the residue action in the Galois case.
The usual facts about unramified lifts and decomposition groups used in this argument are recalled in \cite[Proposition~7.50, Theorem~7.58 and Proposition~8.10]{ANT}.

\begin{proposition}\label{prop:extract}
Assume the hypotheses of \Cref{lem:inertia} and suppose $I_\fq$ is nontrivial and cyclic.
Let $k\subseteq K\subseteq H$ with $I_\fq$ acting faithfully on $K$.
Take $Y\in K^\times$ and a generator $\tau$ of $I_\fq$, and suppose
\begin{equation}\label{eq:criterion}
                         k(Y/\tau Y)=K.
\end{equation}
For $X=Y\cdot c(Y)$ we then have
\[
 \Q(Y)=\Q(Y/\tau Y)=K,\qquad k(X)=K\overline K,\qquad
 \Q(X)=(K\overline K)\cap\R .
\]
The group in \Cref{thm:main} is canonically identified by restriction with $I_\fq$ acting on $K$ and trivially on $\overline K$.
\end{proposition}

\begin{proof}
Lift $\tau$ to $\sigma\in I$.
Write $A=Y/\tau Y$.
By \eqref{eq:criterion}, $A$ generates $K$ over $k$ and hence $Y$ does too, since $G$ is abelian and $k(Y)$ is stable under $\tau$.
Thus $\sigma$ moves both $A$ and $Y$. Each generates $K$ over $\Q$ as well.
Indeed, if $g$ fixes either one and $g\notin\Gk$, the element it fixes lies in $gH$ and must be fixed by $\sigma$, a contradiction.

\paragraph{Descent to the field of the product.}
For $g\in\Gk$ we have $gc\notin\Gk$ because the embedding of $k$ is nonreal.
In particular $\sigma$ fixes $cH$ and $gcH$.
It follows in $\overline{\Q}$ that
\begin{equation}\label{eq:ambient}
                 X/\sigma X=A,\qquad
                 gX=X\ \Longrightarrow\
                 \frac{gY}{Y}=\frac{cY}{gcY}.
\end{equation}
The right side of the second equality is fixed by $\sigma$.
On the left side the restrictions of $g$ and $\sigma$ to $H$ commute, so $gA=A$.
Every element fixing $k(X)$ thus fixes $A$, proving $K\subseteq k(X)$.
Now $Y\in k(X)$ and $cY=X/Y\in k(X)$, and $\Q(cY)=\overline K$.
This proves the asserted equality for $k(X)$ without assuming it normal.

\paragraph{The field over $\Q$.}
Since $A\ne 1$, the element $\sigma$ moves $X$.
If $gX=X$ for an arbitrary $g\in\Gal(\overline{\Q}/\Q)$, at least one of $g,gc$ must lie in $\Gk$.
Otherwise \Cref{lem:inertia} would force $\sigma$ to fix both factors of $gX$.
Both $g$ and $gc$ fix $X$, so the one in $\Gk$ fixes $k(X)$ pointwise.
Thus all embeddings of $k(X)$ over $\Q(X)$ are restrictions of $1$ or $c$.
The two are distinct and $c$ preserves $K\overline K$.
This proves the real-field identity and the degree two assertion.

\paragraph{Intrinsic computation of inertia.}
For any extension of $\fq$, absolute inertia acts on $K$ through the same subgroup, by abelianity, and fixes $\overline K$ pointwise.
In particular it preserves $E=k(X)$ and its image on $E$ is independent of the extension.
It remains to verify that the group computed at a prime $\fp$ of $E$ is no larger.
Take $u\in\Aut_k(E)$ preserving $\fp$ and acting trivially on the residue field.
Extend it to $E_\fp$, then to an automorphism of $\overline{\Q}_p$ over $k_\fq$.
Its residue action fixes the residue field of $E_\fp$.
As the absolute Galois group of $E_\fp$ surjects onto the absolute Galois group of its residue field, we may compose with an automorphism fixing $E_\fp$ to cancel that action.
Restricting the resulting inertia element to the algebraic closure of $\Q$ inside $\overline{\Q}_p$ gives a lift of $u$.
This proves the asserted identification.
\end{proof}

\subsection{Fourier support}

We now specify what the logarithms of $Y$ must accomplish.
For $\chi\in\widehat G=\Hom(G,\C^\times)$ put
\[
 L_\ff(\chi^{-1},s)=\sum_{b\in G}\chi(b)^{-1}\zeta_\ff(b,s),
 \qquad D_\chi=L_\ff'(\chi^{-1},0).
\]
We will use moduli with nonempty finite support and $r+\#\{v:v\mid\ff\}\ge 2$.
For a nontrivial character the complete finite $L$-function has order
\[
  1+\#\{i:\chi(c_i)=1\}
\]
at zero, by the archimedean order formula \cite[(2.5) and Proposition~2.4]{ATCA}.
For the trivial character the order before truncation is $r$.
Deleting an unramified Euler factor adds one to the order precisely if its Frobenius acts trivially.
Thus $D_1=0$, and for $\chi\ne 1$,
\begin{equation}\label{eq:active}
 D_\chi\ne 0\quad\Longleftrightarrow\quad
 \chi(c_i)=-1\ \text{for all }i,\qquad
 \chi|_{G_v}\ne 1\ \text{for all }v\mid\ff .
\end{equation}
Call these characters active.
For an active $\chi$ we have
\begin{equation}\label{eq:euler}
 D_\chi=P_\chi L'(\chi^{-1},0),\qquad
 P_\chi=\prod_{\substack{v\mid\ff\\\chi|_{I_v}=1}}
              (1-\chi(g_v)^{-1}),
\end{equation}
where $g_v$ is any lift of arithmetic Frobenius in $G_v/I_v$.
Here $L$ retains all finite Euler factors.

\Needspace{7\baselineskip}
\begin{restatable}[Logarithms of a unit]{proposition}{logunit}\label{prop:log}
Assume $\ff$ has nonempty support and $r+\#\{v:v\mid\ff\}\ge2$. Let $m_\chi=W$ for all $\chi$, or let $m_\chi=a-\chi(g_\fa)$ for a smoothing prime $\fa$.
There is a unit $Y\in\OO_H^\times$ satisfying
\begin{equation}\label{eq:logunit}
         \log |bY|^2=-\sum_{\chi\in\widehat G}\chi(b)m_\chi D_\chi
                  \qquad(b\in G).
\end{equation}
We may take $Y$ with $c_iY=Y^{-1}$ for every real place. In particular $Y\in K$.
\end{restatable}

We prove this proposition in \Cref{sec:values}.
Fourier inversion identifies the exponential at $b=1$ with \eqref{eq:X} or \eqref{eq:smooth}, respectively.
In particular, the normalization of the logarithm already includes the factor two for a complex place.

Define
\begin{equation}\label{eq:B}
 \Bcal=\{\chi\in\widehat G:\chi(c_i)=-1\text{ for every }i,\
                    \chi|_{I_v}\ne 1\text{ for every }v\mid\ff\}.
\end{equation}
Every character in $\Bcal$ is active, and $\Bcal\subseteq C_0^\perp$, where the superscript denotes the annihilator in the character group.

\begin{lemma}\label{lem:stab}
Suppose $\fq\mid\ff$, $I_\fq=\langle\tau\rangle$, and $\langle\Bcal\rangle=C_0^\perp$.
For the unit in \Cref{prop:log} and any integer $n\ge 1$,
\[
                           k((Y/\tau Y)^n)=K .
\]
\end{lemma}
\begin{proof}
For $A=Y/\tau Y$ the Fourier coefficient of $b\mapsto\log|bA^n|^2$ at $\chi$, using the normalized sum against $\chi^{-1}$, is
\[
                      -n(1-\chi(\tau))m_\chi D_\chi .
\]
This is nonzero for every $\chi\in\Bcal$.
If $\rho\in G$ fixes $A^n$, the function is invariant under translation by $\rho$, so $\chi(\rho)=1$ for all those $\chi$.
Their common kernel is $C_0$ by finite abelian duality.
Conversely $A^n\in K$ by \Cref{prop:log}.
\end{proof}

\begin{remark}\label{rem:smaller}
At any particular level one can replace $\Bcal$ in \Cref{lem:stab} by the set of all active $\chi$ with $\chi|_{I_\fq}\ne1$.
The same proof applies.
This test involves decomposition groups, which can be read from ray groups by deleting $v$ and then taking the Frobenius class there.
\end{remark}

\subsection{A cofinal choice of moduli}\label{sec:level}

We use the ray class exact sequence and reciprocity with the arithmetic convention
\cite[Chapter~I, 1.11 and Chapter~V, Theorems~1.7, 3.5, 3.6 and 5.3]{CFT}.
The following construction also gives finite tests for every choice.

\begin{proposition}\label{prop:level}
Given the initial modulus, one can choose a multiple as in \Cref{thm:main} such that
\begin{enumerate}
\item $k(\sqrt{d_i})\subseteq H$ for all $i$, $|C|=2^r$ and $I_\fq\cap C=1$,
\item the hypotheses of \Cref{lem:inertia} hold, $I_\fq$ is cyclic of order at least three, and
\item $\langle\Bcal\rangle=C_0^\perp$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $P$ be a nonempty finite set of rational primes containing those below the finite part of the input modulus and those below the relative discriminants of the $k(\sqrt{d_i})/k$.
We will take
\begin{equation}\label{eq:modulus}
               \ff=\fq\prod_{\ell\in P}(\ell\OO_k)^m
\end{equation}
with $p$ below $\fq$ outside $P$.
For large $m$ this handles the initial modulus and every quadratic conductor, by the conductor--discriminant formula \cite[Chapter~V, Theorem~3.27 and Remark~3.28]{CFT}.
The action of $c_i$ changes the sign of $\sqrt{d_i}$ alone, so the $c_i$ are independent, and $I_\fq$ acts trivially on all these square roots.
This gives (i).

\paragraph{One prime above $p$.}
Take a finite generating set of $\OO_k^\times$, including torsion.
Choose $p>3$ outside $P$ splitting completely in the normal closure over $\Q$ of the field obtained by adjoining to $k$ a primitive cube root of unity and cube roots of these generators.
Such primes exist by Chebotarev \cite[Chapter~V, Theorem~3.23]{CFT}.
It suffices to search for $p$ split completely in $k$, $p\equiv1\bmod 3$, and a prime $\fq\mid p$ at which all these units reduce to cubes.
Only $\fq$ appears above $p$ in \eqref{eq:modulus}.
The local units at $\fq$ map onto $I_\fq$ through $\F_p^\times$.
By the ray exact sequence the kernel in $\F_p^\times$ consists of residues of totally positive global units congruent to one at the rest of the modulus.
It is contained in $(\F_p^\times)^3$.
This proves (ii) for every $m$.

\paragraph{The other primes.}
Let $s$ be the number of primes of $k$ above $P$.
Increase $m$ until
\begin{equation}\label{eq:large}
                      |I_v|>6s\,2^r\qquad(v\mid\ell,\ \ell\in P).
\end{equation}
Indeed the ideal norm modulo $\ell^m$ descends to $G$, since a totally positive generating element congruent to one at the modulus has positive norm congruent to one modulo $\ell^m$.
On the inertia image of $t\in\Z_\ell^\times\subset\OO_{k_v}^\times$ it has value $t^{\pm[k_v:\Q_\ell]}$.
To see this, approximate $t$ at $v$ and $1$ at all other primes of the modulus by a totally positive element, to the precision of \eqref{eq:modulus}, and take the norm of its principal ideal.
Inverting the local reciprocity convention only inverts the result.
For $t=1+\ell$ the orders of these residues are unbounded with $m$, since no positive power of this rational integer equals $1$ in $\Q_\ell$.
This also works at $\ell=2$.
For the test itself, deleting the full $v$-part $\fm_v$ of $\ff$ removes exactly the inertia group, so
\[
             |I_v|=|\Cl^+_\ff(k)|\,/\,|\Cl^+_{\ff/\fm_v}(k)|.
\]

\paragraph{Counting restrictions.}
The characters with $\chi(c_i)=-1$ for all $i$ form a nonempty coset of $C^\perp$, since characters of subgroups of finite abelian groups extend.
Fix $\theta\in C^\perp$ and take a uniform $\chi$ in this coset.
The restriction to $I_v$ is uniform on a coset of size $|I_v|/|I_v\cap C|$, by applying the extension property in $G/C$.
For both $\chi$ and $\chi\theta$ to belong to $\Bcal$, the forbidden restrictions at $v$ are $1$ and $\theta^{-1}|_{I_v}$.
The total probability of any failure is at most
\[
  \frac{2}{|I_\fq|}+\sum_{\ell\in P}\sum_{v\mid\ell}
                    \frac{2|I_v\cap C|}{|I_v|}
               < \frac23+s\frac{1}{3s}=1.
\]
Thus every $\theta$ is a quotient of two elements of $\Bcal$.
In particular $\Bcal$ is nonempty.
If $r=0$ this proves (iii).
Otherwise a character trivial on $C_0$ takes the same sign on every $c_i$.
The positive sign gives $C^\perp$, and the negative sign gives its translate by any member of $\Bcal$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main,thm:smooth} given \Cref{prop:log}]
Choose the modulus of \Cref{prop:level}.
By \Cref{lem:stab}, \eqref{eq:criterion} holds for $Y^n$ and every generator of $I_\fq$.
By (i) inertia acts faithfully on $K$.
Apply \Cref{prop:extract} to obtain \eqref{eq:fields} and the primitive element in \eqref{eq:A}.
For $r\ge 1$, the group $C_0$ consists of the even products of the $r$ independent involutions $c_i$.
It has order $2^{r-1}$ and acts faithfully on the first $r-1$ square roots.
This proves the last field identity, including the trivial cases $r=0,1$.
Its degree shows that the number of quadratic steps is minimal \emph{starting from $K$}.

For the special smoothing choice take a rational prime $a>dN+1$ coprime to $6\N\ff$ splitting completely in the compositum of the normal closure of $H$ with $\Q(\mu_{NW})$.
Chebotarev guarantees existence.
We can find a suitable $\fa$ without $H$ by enumerating degree-one primes and testing its ray class and the congruence on $a$.
The identity $X_\fa^{1/N}=X^{(a-1)/(NW)}$ proves the last assertion.
Effective computations, including recognition, are detailed in \Cref{sec:effective}.
\end{proof}

The family is genuinely noncyclotomic.
If $H\subseteq k\Q^{\rm ab}$ then $H=kF$ for a finite abelian extension $F/\Q$, by restriction in a finite abelian compositum.
Since $p$ splits completely in $k$, ramification in $kF/k$ is the same at every prime over $p$.
This contradicts (ii) and \eqref{eq:modulus}.

%% file: values.tex
\section{The rank-one calculation}\label{sec:values}

The arithmetic input is the following assertion from \Cref{sec:separate}.
We give a character-by-character proof because a known exponent is useful for recognition.
For mere field separation every positive power works.

\logunit*

Write $\Ubar_H=\OO_H^\times/\mu(H)$ additively.
Extend the real functional $\ell(x)=\log|x|^2$ on this lattice by linearity on coefficient factors.
For an active $\chi$, let $E_\chi=\Q(\chi)$ and set
\[
 U_\chi=\{u\in\Ubar_H\otimes_\Z E_\chi:gu=\chi(g)u\text{ for all }g\in G\}.
\]
For a finite place $\lambda$ of $E_\chi$ use $D=E_{\chi,\lambda}$ and $O=\OO_D$.
Scalar extension to $D$ is over $E_\chi$ for coefficient spaces and over $O$ for local lattices.

\begin{lemma}\label{lem:arithmetic}
For each active $\chi$ there is $z_\chi\in U_\chi$ with
\begin{equation}\label{eq:z}
       -\ell(z_\chi)=D_\chi,\qquad
       W z_\chi,\ (a-\chi(g_\fa))z_\chi
                   \ \in\ \Ubar_H\otimes_\Z\OO_{E_\chi}.
\end{equation}
The vectors satisfy $z_{\nu\chi}=(1\otimes\nu)z_\chi$ for every coefficient embedding $\nu:E_\chi\hookrightarrow\C$.
\end{lemma}

\begin{proof}[Proof of \Cref{prop:log} given \Cref{lem:arithmetic}]
In $\Ubar_H\otimes_\Z\Q(\mu_N)$ take the sum of $m_\chi z_\chi$ over the active characters.
In any integral basis all its coordinates are algebraic integers fixed by the coefficient Galois group.
They are therefore integers.
Choose a unit $Y$ representing the resulting element of $\Ubar_H$.
Applying $\ell$ after $b$ gives \eqref{eq:logunit}.
All summands are odd at each real place, so $Yc_i(Y)\in\mu(H)$.
At an embedding above the $i$th real place this product is positive real.
It must equal one.
Thus the real conjugations invert $Y$ exactly and $C_0$ fixes $Y$.
\end{proof}

\subsection{The comparison at zero}

We spell out the specialization of OpenAI's signed Artin value theorem
\cite[Theorem~1.1, Propositions~2.1, 2.2 and 2.4]{ATCA}.
Take the one-dimensional representation $V=E_\chi(\chi)$ of the absolute Galois group of $k$ and the integer $h=0$.
The use of geometric Frobenius there gives the complete finite function $L(\chi^{-1},s)$ in our convention.
In the notation of \cite[(2.1)--(2.4)]{ATCA}, the invariant space is zero.
The Betti space $B$ has just one column, for the chosen complex place, with entry $1$ on both embeddings.
Let $e$ denote this basis.
The regulator domain is
\[
   \Hom_{E_\chi[G]}(V,\Ubar_H\otimes E_\chi)=U_\chi
\]
by evaluation at $1$, and has dimension one.
If the induced representation over $\Q$ is computed in a larger normal splitting field, taking invariants down to $H$ gives this same rational space.
This is the rational descent and home-sheet identification in \cite[Sections~2.1 and 2.3]{ATCA}.

With brackets denoting determinant lines, the line $[B][U_\chi^\vee]^{-1}$ is identified with $U_\chi$ using $e$.
Equations (2.7) and (2.13) of \cite{ATCA} give its evaluation as $-\ell$.
The minus sign is the rank-one sign in (2.7), and the two summands of (2.13) at the complex place give $2\log|x|$.
Theorem~1.1 of that paper supplies a vector $u_\chi$ over $E_\chi$ evaluating to $L'(\chi^{-1},0)$ at the given coefficient embedding and to the corresponding conjugate-character derivatives at all coefficient embeddings.
Consequently
\begin{equation}\label{eq:zchi}
                         z_\chi=P_\chi u_\chi
\end{equation}
has the prescribed evaluation and equivariance.
Only the coefficient factor is transported here. There is no Galois action on real logarithms in this argument.

The integral assertion of the same theorem says that the finite image of the vector for the \emph{complete} function generates the compact determinant for each stable lattice.
We next translate this statement into the unit lattice.
We work at an arbitrary $\lambda\mid l$, allowing $l=2$.
In this section $l$ is independent of the prime $p$ used in \Cref{sec:separate}.

\subsection{Removing only the auxiliary local conditions}

Take $S$ to consist of all primes of $k$ over the rational primes dividing
$2l\,|\disc k|\,\N\ff$.
This includes every place needed for induction from $k$ to $\Q$ in \cite[Proposition~2.4]{ATCA}.
Only the primes dividing $\ff$ are omitted from $L_\ff$, regardless of $S$.
Let $\Gamma_S$ be the Galois group of the maximal extension of $k$ unramified away from $S$ and infinity, and put $T=O(\chi)$.
For coefficients $M$ use the compact complex and its cohomology
\[
 K_c(M)=\fib\left(C^\bullet(\Gamma_S,M)\longrightarrow
                  \bigoplus_{v\in S\cup S_\infty} C^\bullet(k_v,M)\right),
 \qquad H_c^i(M)=H^i(K_c(M)).
\]
Use continuous cochains and ordinary cochains at every infinite place, including when $l=2$.
The shifted complex $P=K_c(T)[1]$ is perfect in degrees $0,1,2$ by
\cite[Theorem~6.1]{ATC}.
In the fiber convention of \cite[(6.1)--(6.2)]{ATC}, local insertion into $P$ has positive sign.

At each $v\in S$ outside $\ff$, the character is unramified.
Use the complex in degrees $0,1$
\[
 F_v=[O\xrightarrow{\,1-\chi(g_v)^{-1}\,}O].
\]
Its map to local cochains is the identity on constants and sends $b$ in degree one to the unramified cocycle with value $-b$ at geometric Frobenius.
This cocycle exists at each finite precision by repeating a period of the action a multiple of the coefficient exponent times, and then by passage to the limit \cite[proof of Theorem~7.2, p.~28]{ATC}.
Composition with local insertion defines
\begin{equation}\label{eq:cone}
 F=\bigoplus_{\substack{v\in S\\v\nmid\ff}}F_v,\qquad
 Q=\Cone(F\longrightarrow P),\qquad M_i=H^i(Q).
\end{equation}
Keeping the primes of the modulus out of $F$ will simultaneously account for $P_\chi$ and give an integral basis in degree zero.

\begin{lemma}\label{lem:volume}
Over $D$, the only nonzero cohomology of $Q$ is
\[
 M_0\otimes_O D=De,\qquad M_1\otimes_O D=(U_\chi\otimes_{E_\chi}D)^\vee .
\]
Use $e$ to read the determinant of $Q$ as a lattice in $U_\chi\otimes D$.
Under this identification $\det_O Q$ is generated by $z_\chi$.
The map from $H_c^2(T)$ to the rational degree-one space evaluates on a unit vector by pairing, compact factor first, with its positive Kummer class.
\end{lemma}

\begin{proof}
We recall how the local volumes enter the comparison.
The finite comparison in \cite[Proposition~2.2 and its proof]{ATCA} writes the shifted compact determinant as the product of the local identity volumes and the remaining line $[B][U_\chi^\vee]^{-1}$, with scalars extended to $D$.
Indeed, with all local conditions filled, including infinity, the table in that proposition has only the degree-two term $U_\chi^\vee\otimes D$ in our case.
Retaining the infinite local condition on the compact side puts back $B\otimes D$ in shifted degree zero.
The degree-two quotient of compact cohomology is given by the cup pairing with the opposite finite Selmer group, which is the Kummer realization of $U_\chi\otimes D$.
Proposition~2.4 there identifies these maps over $k$. In particular there is no division by a field degree under induction.

Each finite pair uses the same basis in both terms for its identity volume.
Away from $l$ the comparison uses the unramified pair on inertia invariants.
At $v\mid l$ the rational pair is crystalline. By \cite[Proposition~2.4, pp.~16--17]{ATCA}, Frobenius cycles the residue embeddings and the return map on inertia invariants is geometric Frobenius.
On a nonfixed line, contraction of the identity volume gives $1-\chi(g_v)^{-1}$.
On a fixed line, the kernel is measured by constants and the cokernel by the trace from the maximal unramified subfield of $k_v$.
The parameter one is the unramified additive character with value one at arithmetic Frobenius.
The product of the nonzero eigenvalues of $1-\varphi$ on this cycle is the residue degree, which cancels against the trace of $1$.
This identifies the rational maps and volumes of $F_v$ also at $v\mid l$.
We only compare volumes over $D$ here.

For $v\mid\ff$ the inertia invariants are either zero or the local pair is acyclic over $D$, by \eqref{eq:active}.
Hence leaving out those pairs has no effect on rational cohomology.
Taking the cone in \eqref{eq:cone} divides $\det P$ by $\det F$.
All remaining finite pairs contract with product $P_\chi$, since the identity volume of $[D\xrightarrow{x} D]$ in degrees $0,1$ contracts to $x$.
Thus the generator provided by \cite[Theorem~1.1]{ATCA} for $T$ has coordinate $P_\chi u_\chi$ after division by the integral identity volumes of $F$.
A permutation sign in ordering determinant factors is a unit of $O$ and does not affect this lattice statement.
\end{proof}

\begin{lemma}\label{lem:zero}
We have $M_{-1}=0$ and $M_0=Oe$ via the complex-place insertion.
\end{lemma}
\begin{proof}
There are no global invariants of $T$.
We first prove that any class in $H^1(\Gamma_S,T)$ which is zero at infinity and at $v\mid\ff$, and unramified at the remaining primes of $S$, is zero.
Its restriction to $H$ is an everywhere unramified additive character with values in $O$.
It factors through a finite class group by class field theory, hence vanishes.
Inflation--restriction reduces the class to $H^1(G,T)$.
Averaging over the field $D$ gives a cocycle $g\mapsto(\chi(g)-1)x$ with $x\in D$.
At any one $v\mid\ff$ it is a coboundary over $O$.
As $\chi|_{G_v}\ne1$, comparison with this coboundary gives $x\in O$.

It follows first that $H^0(P)$ is exactly the sum of the local invariants.
The summands at $v\mid\ff$ and the real places vanish.
Those at auxiliary primes are precisely $H^0(F)$, inserted injectively.
The remaining summand is $Oe$.
Next, a class in the kernel of $H^1(F)\to H^1(P)$ comes from a global class satisfying the conditions in the preceding paragraph, by the compact exact sequence.
This global class vanishes, and inflation from each residue field is injective on $H^1$.
This proves injectivity over $O$, including on the possible torsion of $H^1(F)$.
The long exact sequence of \eqref{eq:cone} now gives the claim.
\end{proof}

\subsection{A bound for the denominator}

Write $M_{1,\mathrm{fr}}=M_1/(M_1)_{\mathrm{tors}}$.
The group $M_2=H_c^3(T)$ is finite by \Cref{lem:volume}.
We check both lattices that can introduce denominators.

\begin{lemma}\label{lem:dual}
Inside $\Ubar_H\otimes_\Z D$ we have
\[
     \Hom_O(M_{1,\mathrm{fr}},O)\ \subseteq\ \Ubar_H\otimes_\Z O .
\]
The $O$-module $M_2$ is cyclic and is killed by both $W$ and $a-\chi(g_\fa)$.
\end{lemma}

\begin{proof}
Use the Tate dual lattice $T'=O(\chi^{-1})(1)$ and write
$J=(T'\otimes_O D)/T'$.
Choose an $O$-generator $\lambda_0$ of $\Hom_{\Z_l}(O,\Z_l)$, a free module of rank one since it is the inverse different of a local field.
Then $(x,y)\mapsto\lambda_0(xy)$ is perfect over $\Z_l$.
This choice avoids an index from the different when the coefficient field is ramified.
Use the induced pairing modulo $l^j$ to identify the Tate dual of $T/l^jT$ with $T'/l^jT'$.
With $\star$ denoting continuous Pontryagin duality into $\Q_l/\Z_l$, \cite[Lemma~6.2]{ATC} gives
\begin{equation}\label{eq:dual}
 H_c^2(T)^\star=H^1(\Gamma_S,J),\qquad
 H_c^3(T)^\star=H^0(\Gamma_S,J).
\end{equation}
Indeed the dual of reduction is multiplication by $l$ between the successive finite quotients of $T'$, whose direct limit is $J$.
The compact groups at finite precision are finite, so their inverse systems have vanishing first derived limit.
The cochains reduce surjectively, and continuous cohomology with discrete coefficients commutes with this direct limit.
These are the same limit conventions as in \cite[(73.10)]{ATCA}, where the coefficient is trivial.

For the first assertion take $u\in\Hom_O(M_{1,\mathrm{fr}},O)$.
Let $r(u)\in H^1(\Gamma_S,T'\otimes D)$ be its rational Kummer class under \Cref{lem:volume}.
Every $x\in H_c^2(T)$ pairs with $r(u)$ in $O$, because its image in rational cohomology belongs to $M_{1,\mathrm{fr}}$.
Under \eqref{eq:dual}, the image of $r(u)$ in $H^1(\Gamma_S,J)$ evaluates on $x$ by applying the $\Q_l$-linear extension of $\lambda_0$ to this pairing and reducing modulo $\Z_l$.
This follows by clearing a power of $l$ in the cocycle and using the finite cup products.
All these evaluations vanish.
Thus $r(u)$ lifts to $H^1(\Gamma_S,T')$.

Restrict the lift to $H$, where the finite character is trivial.
For $S_H$ the primes above $S$, the integral Kummer group here is
$\OO_{H,S_H}^\times\otimes_\Z O$.
Indeed at level $l^j$ the cokernel of the Kummer map on $S_H$-units modulo $l^j$ is $\Cl(\OO_{H,S_H})[l^j]$, and the inverse limit under multiplication by $l$ is zero.
Restriction of the rational class is the Kummer class of $u$ by \cite[(2.4) and Proposition~2.4]{ATCA}.
Ordinary units modulo torsion are saturated in $S_H$-units modulo torsion, since the quotient embeds in a free group of valuations.
This proves the inclusion.

For the second assertion $H^0(\Gamma_S,J)$ is a finite submodule of a copy of $D/O$.
In fact after restriction to $H$ it lies in
$\mu_{l^\infty}(H)\otimes_{\Z_l}O$, so it is killed by $W$.
It is cyclic over the discrete valuation ring $O$, and so is its Pontryagin dual, by the perfect pairing above.
For $l\ne a$ the module $J$ is unramified at $\fa$, and an arithmetic Frobenius lift there acts as $a\chi(g_\fa)^{-1}$.
Its fixed elements are killed by $a-\chi(g_\fa)$.
For $l=a$ we have $\mu_{a^\infty}(H)=1$ since $a-1>dN$.
The annihilators pass to the dual, giving the desired assertions for $M_2$.
\end{proof}

\begin{proof}[Proof of \Cref{lem:arithmetic}]
Let $\pi$ be a uniformizer of $O$, and $t_1,t_2$ the lengths of $(M_1)_{\mathrm{tors}}$ and $M_2$.
With $e$ fixed by \Cref{lem:zero}, the determinant lattice of $Q$ is
\begin{equation}\label{eq:lattice}
           \pi^{t_1-t_2}\Hom_O(M_{1,\mathrm{fr}},O).
\end{equation}
Indeed, diagonalizing a finite free model over $O$, an elementary block $O\xrightarrow{\pi^j}O$ contributes $\pi^j$ in degrees $0,1$ and $\pi^{-j}$ in degrees $1,2$.
The remaining degree-one free part has rank one and contributes its dual.
By \Cref{lem:volume} the lattice in \eqref{eq:lattice} is generated by $z_\chi$.
Since $M_2$ is cyclic, each of its two annihilators in \Cref{lem:dual} has valuation at least $t_2$.
Multiplying $z_\chi$ by either puts it in the dual lattice of $M_{1,\mathrm{fr}}$ and hence in $\Ubar_H\otimes O$.
Intersecting over all finite places proves \eqref{eq:z}.
\end{proof}

%% file: computation.tex
\section{Effective recognition and reciprocity}\label{sec:effective}

We separate the algebraic and analytic parts of the construction.
An approximation to an unspecified algebraic number need not come with a stopping rule for exact recognition.
Here one can bound both the degree and the size of all conjugates before approximating the input.

\subsection{Ray data without a class field equation}

We start with a defining equation for $k$, a specified nonreal embedding and a modulus.
Integral bases, ideals, residue rings and signs at real places can be computed by finite lattice and polynomial arithmetic.
For example, an order lies in the ring of integers, which lies in the trace dual of the order.
Enumerating the finite quotient and testing integrality gives the full ring.

For clarity, the principal ideal and unit computations also have terminating searches.
By the unit theorem \cite[Theorems~5.1 and 5.9]{ANT}, enumeration of units with interleaved refinements of interval determinants finds a full-rank independent system of logarithms.
Use coordinates $n_v\log|x|_v$ at infinity with ordinary moduli and $n_v=[k_v:\R]$.
For a generator of an integral ideal $\fb$, subtract $(n_v\log(\N\fb)/d)_v$ and translate by this system into a bounded parallelepiped in the sum-zero hyperplane.
This bounds every embedding of a possible reduced generator effectively.
There are only finitely many integral lattice points within these bounds, and equality of principal ideals is exact.
For the unit ideal the same enumeration supplies representatives modulo the independent units, including torsion.
Minkowski's bound \cite[Theorem~4.3]{ANT} now supplies ideal class representatives.
Using the exact sequence
\[
 \OO_k^\times\longrightarrow
       (\OO_k/\ff)^\times\times\{\pm1\}^{r}
       \longrightarrow G\longrightarrow\Cl(k)\longrightarrow 1
\]
and choosing representatives prime to $\ff$ by approximation gives a finite presentation of $G$.
In particular one may lift generators of $\Cl(k)$ and evaluate their relations by the residue and sign data of principal generators.
Reduction of the modulus gives the needed maps of ray groups.
Thus the tests in \Cref{prop:level} and the search for $\fa$ require no equation for $H$.

\subsection{Identifying a single input}\label{sec:recognition}

Write $X$ for either input in \Cref{thm:main,thm:smooth}, or the permitted root $X_\fa^{1/N}$.
For the unit $Y$ of \Cref{prop:log} put $X_b=|bY|^2$.
For the permitted root use the unit for \eqref{eq:X} raised to $(a-1)/(NW)$, so $m_\chi=(a-1)/N$.
The indices $b$ translate the ray classes in \eqref{eq:logunit}. We make no assumption that $G$ acts on $k(X)$ or that the $X_b$ are conjugates of $X$.
Choose a rational $B>1$ larger than every $X_b$ using the uniform bound in \Cref{sec:analysis}.
There is no need to identify any other $X_b$.

Every embedding of $H$ extending the chosen embedding of $k$ is obtained by an element of $G$.
Those extending the conjugate embedding are their complex conjugates.
At every embedding over a real place we have $|Y|=1$ by the inversion relation.
Thus every conjugate of either $Y$ or $cY$ has modulus less than $\sqrt B$, and every conjugate of $X$ has modulus less than $B$.
Since $X\in H\overline H$ we have the bounds
\begin{equation}\label{eq:recognition}
 [\Q(X):\Q]\le D_0=(dN)^2,\qquad
 \max_j|a_j|\le (1+B)^{D_0}
\end{equation}
for the coefficients $a_j$ of its monic minimal polynomial, by elementary symmetric functions.
For an additional positive integer power $n$, use the same degree bound and replace $B$ by $B^n$.

Enumerate the monic integral polynomials within \eqref{eq:recognition}.
Isolate and deduplicate their real roots by exact polynomial arithmetic.
Refine an enclosing interval for the one input until only one candidate remains.
This terminates because the list is finite, the actual root belongs to it, and distinct roots are separated by a positive distance.
The argument proves computability. The size of this enumeration makes it unsuitable as a practical complexity bound.

\subsection{Uniform bounds and certified evaluation}\label{sec:analysis}

The evaluation of \eqref{eq:logunit} can be carried out using ideal sums on absolutely convergent lines.
For each active $\chi$ let $\xi$ be the primitive character inducing $\chi^{-1}$ and put $Q_\xi=|\disc k|\N\ff_\xi$, where $\ff_\xi$ is the finite conductor.
It is obtained by testing factorization through smaller ray groups.
Set
\[
 \Gamma_{\R}(s)=\pi^{-s/2}\Gamma(s/2),\quad
 \Gamma_{\C}(s)=2(2\pi)^{-s}\Gamma(s),\quad
 \Lambda_\xi(s)=Q_\xi^{s/2}\Gamma_{\R}(s+1)^r\Gamma_{\C}(s)L(\xi,s).
\]
Each real place is odd, and $\Gamma_{\C}(s)=\Gamma_{\R}(s)\Gamma_{\R}(s+1)$.
The primitive functional equation and strip bound \cite[(2.1)--(2.3), Lemma~2.1]{Zaman} give an entire function with
\[
        \Lambda_\xi(s)=w_\xi\Lambda_{\bar\xi}(1-s),\qquad
        |w_\xi|=1,\qquad L'(\xi,0)=\tfrac12\Lambda_\xi(0).
\]
The last identity uses $\Gamma_{\R}(1)=1$ and the residue $2$ of $\Gamma_\C$ at zero.

For $u\in\{-1,0,1,2\}$ and rational $T>0$ write
\[
 J_\xi(u,T)=\frac{1}{2\pi i}\int_{\Re z=3}
            \frac{e^{z^2}T^z}{z}\Lambda_\xi(u+z)\,dz .
\]
For $u=0,2$, shifting to $\Re z=-3$, using the functional equation and replacing $z$ by $-z$ gives
\begin{equation}\label{eq:contour}
 \Lambda_\xi(u)=J_\xi(u,T)+w_\xi J_{\bar\xi}(1-u,T^{-1}).
\end{equation}
The Gaussian kills the horizontal integrals by the strip bound in the middle and absolute convergence and reflection on the two sides.
For $\sigma=u+3\ge2$ the integrand on $z=3+it$, including $1/(2\pi)$, is bounded in absolute value by $C_\xi(u,T)e^{-t^2}$, where
\[
 C_\xi(u,T)=\frac{e^9 T^3}{6\pi}\,Q_\xi^{\sigma/2}
 \Gamma_{\R}(\sigma+1)^r\Gamma_{\C}(\sigma)\zeta(\sigma)^d .
\]
This follows from Euler's integral for $\Gamma$ and the bound $\zeta_k(\sigma)\le\zeta(\sigma)^d$ on the Euler product.
In particular $|J_\xi(u,T)|\le\sqrt\pi C_\xi(u,T)$.
With $C_*$ defined by replacing $Q_\xi$ by $|\disc k|\N\ff$, and $\omega$ the number of primes dividing $\ff$, we obtain from \eqref{eq:euler}, \eqref{eq:logunit} and \eqref{eq:contour}
\begin{equation}\label{eq:bound}
 |\log X_b|\le \frac{\sqrt\pi}{2}\,N M 2^\omega
                   \bigl(C_*(0,1)+C_*(1,1)\bigr),
\end{equation}
where one may use $M=W$ in \eqref{eq:X} and $M=a+1$ for both smoothed choices.
An upper rational approximation to the exponential of this bound gives $B$.

For evaluation, the Gaussian tail outside $[-R,R]$ is at most $e^{-R^2}/R$ for $R>0$.
The absolute tail of the ideal series past norm $J$ is at most $J^{-1/2}\zeta(\sigma-1/2)^d$, by comparison term by term.
Both estimates can be used in the displayed integrand bound.
On a compact interval, mesh integration with a derivative bound then suffices.
The finite ideal sum differentiates termwise, and for the gamma derivatives one can use
$\int_0^\infty x^{b-1}e^{-x}|\log x|\,dx$ for real part $b>0$.
This bound and the gamma integrals themselves are effective by splitting at $1$, integrating the power and logarithmic bounds at zero and using an integer-power exponential tail at infinity.

One can even obtain $w_\xi$ from \eqref{eq:contour}.
Compute the nonzero $\Lambda_\xi(2)$ by absolute convergence.
For $T=2^{-j}$ the bound on $J_\xi(2,T)$ tends to zero.
Increase $j$ until this bound is less than a positive lower bound for $|\Lambda_\xi(2)|$.
Then $J_{\bar\xi}(-1,T^{-1})\ne0$, and \eqref{eq:contour} at $2$ determines $w_\xi$ to any precision.
Using it at $0$ finishes the computation.
Alternatively, in degree three one can evaluate the single gamma product directly as in \Cref{sec:cubic}.

\subsection{Finite operations in the recognized field}

Form the embedded compositum $E=k(X)$ using root isolation.
Factor $\fq$ there and find all $k$-automorphisms by finding the roots in $E$ of the minimal polynomial of $X$ over $k$.
For instance, because the polynomial is monic integral, bounds for the roots under every embedding give a finite search in $\OO_E$.
Test preservation of one prime $\fp$ and equality on its residue field using an integral basis.
By \Cref{prop:extract}, any generator of the resulting group yields $A$.
After adjoining the prescribed square roots, the resulting field is $H$.

For a prime $v\nmid\ff$ choose a prime of $H$ above it.
Among the $k$-automorphisms preserving this prime there is a unique one inducing the $(\N v)$-power map on residues, since inertia is trivial.
It is independent of the chosen prime by abelianity.
Multiplication gives the Artin labels of arbitrary ideals prime to $\ff$.
For a target quotient of the original ray group, compose the reduction map with that quotient and solve the linear fixed-space equations for the kernel.
If $b_1,\ldots,b_j$ is a $k$-basis of the fixed field, testing $\sum_i t^{i-1}b_i$ for successive nonnegative integers $t$ gives a primitive element.
Each pair of distinct embeddings excludes only finitely many $t$.

%% file: cubic.tex
\section{The elliptic gamma input}\label{sec:cubic}

Suppose $r=1$, so $k$ is a complex cubic field.
The real place ramifies in $H$ by \Cref{prop:level}(i).
Equivalently, all units congruent to one modulo $\ff$ are positive at the real place.
Indeed a negative unit in this congruence group would kill the real sign in the ray class exact sequence.
Together with the condition on $\fa$ this gives the hypotheses of \cite[Section~2.2]{BCG}.

For an integral ideal $\fb$ prime to $\fa\ff$ in the class $b$, put $\mathcal L=\ff\fb^{-1}$ and let $m$ generate $\ff\cap\Z$ positively.
An admissible parameter has the form $h=\lambda/m$ with $\lambda\in\mathcal L$,
\[
          h\equiv 1\pmod{\mathcal L},\qquad
          \lambda/a\ \text{generating }\fa^{-1}\mathcal L/\mathcal L .
\]
Choose a generator $\eta$ of the latter quotient.
Solve $\lambda\equiv m\bmod m\mathcal L$ and $\lambda\equiv a\eta\bmod a\mathcal L$ by the Chinese remainder theorem.
Both prescribed residues belong to $\mathcal L$ and $(a,m)=1$.

\begin{proof}[Proof of \Cref{cor:gamma}]
With the preceding choices the limit formula \cite[(3.1), (3.3), Theorem~3.2 and (4.31)]{BCG} reads
\begin{equation}\label{eq:BCG}
        \log |\Gamma_{\fa,h}(\mathcal L)|^2
             =\zder{g_\fa b}-a\zder{b}.
\end{equation}
The class in the partial sum is $b$, since an ideal $\mathfrak c$ in that class has $\mathfrak c\fb^{-1}=(x)$ with $x$ positive at the real place and congruent to one modulo $\ff$.
Integrality of $\mathfrak c$ then gives $x\in1+\ff\fb^{-1}$, and conversely.
Taking $\fb=\OO_k$ yields the formula for $X_\fa$.
Since $C_0=1$, \Cref{thm:smooth} gives the asserted fields.
Even for an arbitrary smoothing prime the modulus and its inverse are algebraic integers, since their $2N$th powers are.
\end{proof}

For use in the example we record the product explicitly.
Orient $k\otimes\R$ by the real embedding followed by the real and imaginary coordinates of the given complex embedding.
Let $\eps$ generate the positive units congruent to one modulo $\ff$ with real value below one.
Take the primitive integral linear form $a_0$ on $\mathcal L$ and $b_0=\eps a_0$, i.e.\ $b_0(x)=a_0(\eps^{-1}x)$, as in \cite[Lemma~2.1]{BCG}.
Both vanish on $\lambda$.
The oriented cross product of $a_0,b_0$ is a positive multiple of a primitive vector $\gamma$ on $\Q\lambda$.
For $\alpha,\beta$ pairing positively with $a_0,b_0$, respectively, and trivially with the other form, the sign is chosen by
\[
                        \Im(\alpha/\gamma)<0<\Im(\beta/\gamma).
\]
Here and in the products we identify elements with their complex images.
Let $C_{+-}$ be the cone $a_0>0,\ b_0\le 0$ and $C_{-+}$ the cone $a_0\le 0,\ b_0>0$.
For $M=\mathcal L$ or $\fa^{-1}\mathcal L$ let $\gamma_M$ be the primitive vector of $M$ on the positive ray of $\gamma$.
Equations (2.4), (2.13) and Definition~2.3 of \cite{BCG} give
\begin{equation}\label{eq:cones}
 \mathcal G(M)=
 \frac{\displaystyle\prod_{\delta\in(C_{+-}\cap M)/\Z\gamma_M}
   (1-e^{-2\pi i(\delta-h)/\gamma_M})}
 {\displaystyle\prod_{\delta\in(C_{-+}\cap M)/\Z\gamma_M}
   (1-e^{2\pi i(\delta-h)/\gamma_M})},
 \qquad
 \Gamma_{\fa,h}(\mathcal L)=
 \frac{\mathcal G(\fa^{-1}\mathcal L)}{\mathcal G(\mathcal L)^a}.
\end{equation}
These products can themselves be evaluated with error bounds.
Modulo the line, each cone is a finite union of translates of a nonnegative integer span of its two edge vectors, by taking a half-open parallelogram with the prescribed strict edge.
The exponentials on each translate have moduli $u v^i w^j$ for $i,j\ge0$ and computable $0<u,v,w<1$, by the two strict imaginary-part inequalities and $h/\gamma_M\in\Q$.
For instance, outside $0\le i,j<L$ the sum of absolute logarithmic series is at most
$u(v^L+w^L)/((1-u)(1-v)(1-w))$.
Thus the cubic procedure can work directly from the one squared modulus.

\subsection{A noncyclotomic quadratic extension}\label{sec:example}

We now work at a small level for which no enlargement is needed.
In this example the classical class number formula supplies the unit, independently of \cite{ATCA,ATC}.
Let $t$ be the upper half-plane root of $T^3-T-1$ and $t_0$ the real root.
Take
\begin{equation}\label{eq:example}
 k=\Q(t),\qquad \ff=\fq=(19,t-6),\qquad \fa=(11,t-6),
 \qquad y+y^{-1}=t^2,\quad |y|>1 .
\end{equation}
The choice of $y$ is unique since $t^2$ is nonreal.
The same base field occurs in \cite[Section~5.4]{BCG} with $\ff=(5)$ and smoothing norm seven.

\begin{proposition}\label{prop:example}
With $R=|y|^2$ and any admissible $h$, the ray class field is $H=k(y)$, and
\[
 V=|\Gamma_{\fa,h}(\fq)|^2=R^{-5},\qquad
 X_\fa=V^2=R^{-10},\qquad
 V/\iota(V)=y^{-10},\qquad X_\fa/\iota(X_\fa)=y^{-20}.
\]
Here $k(V)=k(X_\fa)=H\overline H$ is nonnormal of degree eight over $k$.
The two quotients each generate $H$ over $\Q$.
\end{proposition}

\begin{proof}
The polynomial of $t$ is irreducible by the rational root test and has squarefree discriminant $-23$, so $\OO_k=\Z[t]$.
We have $1.3247<t_0<1.3248$ and $|t|^2=1/t_0$.
The element
\[
                     \Delta=t^4-4=t^2+t-4
\]
belongs to $\fq$ and has norm $-19$.
Thus it generates $\fq$ and is nonsquare.
The order $\OO_k[y]$ has squarefree relative discriminant $\fq$, so it is maximal in $L=k(y)$.
The real place ramifies since $t_0^2<2$.
The relative conductor is therefore $\fq$ times the real place, and $|\disc L|=23^2\cdot19=10051$.

Minkowski's bounds for $k,L$ are less than two and four respectively.
Both $2$ and $3$ are inert in $k$ by reduction of the cubic, so $L$ has no ideals of norm two or three.
Thus both class numbers are one.
The positive unit $t$ reduces to $6$ of order nine in $\F_{19}^\times$.
Together with $-1$ this gives a subgroup of order $18$ in the residue and sign group of order $36$.
The narrow ray class number is at most two, and the conductor of $L$ forces equality and $H=L$.
The prime $19$ has type $(1,2)$ in $k$.
Only its degree-one prime ramifies in $L$.
If $L\subseteq k\Q^{\rm ab}$, then $L$ would be the compositum of $k$ and a quadratic field, since $k\cap\Q^{\rm ab}=\Q$.
Ramification at $19$ in that quadratic field would persist at both primes after unramified base change, which is impossible.

\paragraph{The relative regulator.}
Both fields have just the roots of unity $\pm1$.
A quadratic cyclotomic subfield of $L$ would give the excluded compositum, and a cyclotomic subfield of degree six would make $L/\Q$ abelian, impossible since $k/\Q$ is nonnormal.
This exhausts the possible nontrivial degrees dividing six.
The unit ranks of $k,L$ are one and two.
The finite calculations in \Cref{app:units} show that $t$ generates the positive units of $k$ and $-1,y$ generate the kernel of the relative unit norm.
Direct substitution gives
\[
             \N_{L/k}\bigl(-2+2t^2+(t-t^2)y\bigr)=t .
\]
The norm image consists of positive units and hence equals $\langle t\rangle$.
The image of $\langle-1,t,y\rangle$ is $\langle t^2\rangle$, so its index is two.
Taking logarithms at the complex place above the real embedding and at the chosen complex embedding gives, for the columns $t,y$,
\[
  \begin{pmatrix}2\log t_0&0\\-\log t_0&\log R\end{pmatrix}.
\]
Dividing the absolute determinant by two gives $R_L/R_k=\log R$ for the usual regulators.

\paragraph{The exact value.}
Let $\chi$ be the nontrivial character of $L/k$.
The factorization $\zeta_L=\zeta_k L(\chi,\cdot)$ and the leading term $-h_F R_F/|\mu(F)|$ at zero \cite[(4) and (7)]{Das} give $L'(\chi,0)=\log R$.
The character ramifies at $\fq$, and the truncated trivial character has order two at zero.
Hence $\zeta_\fq'(1,0)=\tfrac12\log R$.
At $\fa$, $\Delta$ reduces to $5$, a nonzero square modulo $11$, so $g_\fa=1$.
Equation \eqref{eq:BCG} gives $V=R^{-5}$.

Inertia at $\fq$ exchanges $y$ and $y^{-1}$ and fixes $\bar y$ by \Cref{lem:inertia}.
Apply \Cref{prop:extract} with $Y=y^{-5}$ and then with $Y=y^{-10}$.
Each quotient differs from its inverse, so \eqref{eq:criterion} holds.
The recurrence $S_0=2$, $S_1=t^2$, $S_{j+1}=t^2 S_j-S_{j-1}$ for $S_j=y^j+y^{-j}$ gives the two relative minimal polynomials
\begin{align*}
 y^{-10}:\quad &Z^2-(-38-4t+25t^2)Z+1,\\
 y^{-20}:\quad &Z^2-(1242+729t-1259t^2)Z+1 .
\end{align*}

\paragraph{The nonnormal field.}
Let $F$ be the splitting field of the cubic, of degree six over $\Q$.
Label its roots $t_1=t,t_2=\bar t,t_3=t_0$ and set $\Delta_i=t_i^4-4$.
For a prime of $F$ over $19$ exactly one $t_i$ reduces to $6$.
By transitivity, each $i$ occurs at some prime.
There the valuation of $\Delta_i$ is one and those of the other two are zero, since $19$ is unramified in $F$ and $(\Delta)=\fq$.
The three square classes are therefore independent.
Now
\[
       H\overline H=F(\sqrt{\Delta_1},\sqrt{\Delta_2})
\]
has degree four over $F$, and the transposition fixing $t_1$ carries this field to the distinct field with $\sqrt{\Delta_3}$ in place of $\sqrt{\Delta_2}$.
This proves the degree and nonnormality assertions.
\end{proof}

In particular $[\Q(V):\Q]=12$ by \Cref{prop:extract}.
We give an explicit check on the recognized real root.
Put $s_i=-2-5t_i+4t_i^2$, the three conjugates of $S_5$.
For each $i<j$, the four products of roots of $Z^2-s_iZ+1$ with roots of $Z^2-s_jZ+1$ satisfy
\[
 Z^4-s_i s_j Z^3+(s_i^2+s_j^2-2)Z^2-s_i s_j Z+1=0 .
\]
The product of the three quartics is rational and vanishes at $V$.
Its degree proves that it is the minimal polynomial.
In expanded form it is
\begin{equation}\label{eq:minimal}
\begin{aligned}
 &Z^{12}-31Z^{11}-240Z^{10}-1472Z^9-9061Z^8-70473Z^7-110711Z^6\\
 &\hspace{17mm}{}-70473Z^5-9061Z^4-1472Z^3-240Z^2-31Z+1 .
\end{aligned}
\end{equation}
There are at most two positive roots by the sign changes, and $V,V^{-1}$ are two distinct ones.
Thus $V$ is its unique root in $(0,1)$.

\subsection{An explicit quotient using only the real root}\label{sec:rational}

In this example one can evaluate the quotient in $k(V)$ by a rational expression.
The formula uses the specified embedding of $t$ and the unique root of \eqref{eq:minimal} in $(0,1)$.
Put
\[
 s=-2-5t+4t^2,\quad b=2-s,\quad d'=31-sb,\quad w=V+V^{-1}.
\]
Then
\begin{equation}\label{eq:explicit}
   s'=\frac{4+d'-s^2-w^2}{b-sw},\qquad
   U=\frac{s'-Vs}{V^{-1}-V},\qquad
   \frac{V}{\iota(V)}=U^2 .
\end{equation}
In fact the $s_i$ are roots of $Z^3-2Z^2+31Z+59$, by taking the norm of $Z-s$ from $k$.
Hence $s_2+s_3=b$ and $s_2s_3=d'$.
Divide the quartic for the pair $(1,2)$ by $V^2$ to get
\[
             w^2-ss_2w+s^2+s_2^2-4=0.
\]
Eliminating $s_2^2=bs_2-d'$ gives $s'=s_2$.
Indeed $b-sw=2-(1+w)s\ne0$ since $\Im s=(-5-4t_0)\Im t\ne0$, and $V^{-1}-V>0$.
Writing $u=y^{-5}$, we have $s=u+u^{-1}$ and $s_2=V/u+u/V$.
These two equations give $U=u$ and prove \eqref{eq:explicit}.

In particular the procedure recovers a unit $U$ whose squared modulus equals $V$.
It does not identify the original complex elliptic gamma value with $U$.
The distinction is visible in the separate interval calculations in \Cref{app:product}.

%% file: verification.tex
\section{Exact and interval checks for the cubic example}\label{app:units}

We give the finite checks behind \Cref{prop:example} and an independent evaluation of the product.
The files \texttt{exact.py} and \texttt{gamma\_balls.py} implement the two calculations.
The first uses only integer and rational arithmetic. It also verifies \eqref{eq:minimal} by a polynomial norm and checks the traces of $U,U^2,U^4$ from \eqref{eq:explicit} after clearing denominators modulo the two quartics involving $t_1$.

\subsection{Two unit tests}

For $z=x+bt+ct^2$ the three traces of $z,tz,t^2z$ form the column
\[
 \begin{pmatrix}A\\ B\\ C\end{pmatrix}
 =\begin{pmatrix}3&0&2\\0&2&3\\2&3&2\end{pmatrix}
    \begin{pmatrix}x\\b\\c\end{pmatrix},\qquad
 \begin{pmatrix}x\\b\\c\end{pmatrix}
 =\frac1{23}\begin{pmatrix}5&-6&4\\-6&-2&9\\4&9&-6\end{pmatrix}
     \begin{pmatrix}A\\B\\C\end{pmatrix}.
\]
Thus each box of integral traces can be enumerated by testing divisibility of the three numerators by $23$.
Compute the norm of each retained element as the determinant of multiplication in the power basis.
\Cref{tab:units} records the tests.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}llrl@{}}
\toprule
Bounds on $(|A|,|B|,|C|)$ & Test on $z$ & Integral triples & Survivors\\
\midrule
$(3,3,4)$ & $\N z=1$, real interval & 19 & $1,t$\\
$(6,7,7)$ & $\N(z^2-4)=-19$ & 125 & $\pm t^2,\ \pm(t^2+t-2)$\\
\bottomrule
\end{tabular}
\caption{The third column counts triples giving integral power-basis coefficients before the tests. In the first row the interval is $[1,t_0]$ at the real embedding.}
\label{tab:units}
\end{table}

If $z$ is a positive unit with real value in $[1,t_0]$, then $|z|\le1$ in the chosen complex embedding.
For $j=0,1,2$, the absolute trace of $t^jz$ is at most $t_0^{j+1}+2t_0^{-j/2}$, giving the first box.
For each candidate in that row, substitute $1.3247<t_0<1.3248$ term by term and keep those intervals meeting $[1,1.3248]$.
The two survivors are the endpoints themselves.
This proves that $t$ generates the positive unit group.

The kernel of the relative norm on units has rank one, since the norm image contains $t^2$.
If $y$ is not a generator modulo torsion, then $y=\pm v^j$ for some relative norm-one unit $v$ and $j\ge2$.
Put $z=v+v^{-1}\in\OO_k$.
At the real embedding its absolute value is at most two, since $v$ has modulus one above that place.
In the chosen complex embedding $|y|-|y|^{-1}\le|t|^2<1$ gives $1<|y|<2$.
Thus $1<|v|<\sqrt2$ and $|z|\le\sqrt2+1/\sqrt2<2.2$.
The bounds $2t_0^i+4.4t_0^{-i/2}$ on the traces for $i=0,1,2$ give the second box.

Since $v$ generates $L$ over $k$, $\fq$ divides the relative order discriminant $(z^2-4)$.
Conversely $(y-y^{-1})/(v-v^{-1})$ is, up to sign, a sum of powers of $v$ invariant under $v\mapsto v^{-1}$, hence belongs to $\OO_k$.
Squaring gives $(z^2-4)\mid(t^4-4)$.
The norm is negative by the real embedding, so it is $-19$.
The survivors in the second row are precisely $\pm(y+y^{-1})$ and $\pm(y^2+y^{-2})$.
Solving the corresponding quadratics gives no root of modulus strictly between $1$ and $|y|$.
This proves the assertion about the relative units.

\subsection{Orientation and the product}\label{app:product}

Take $h=-3+2t+4t^2$ and $\lambda=19h$.
We have $h\equiv1\bmod\fq$.
Modulo $11$, the cubic is $(T-6)(T^2+6T+2)$, and $h$ is four times the second factor and nonzero at $T=6$.
Thus $\lambda/11$ generates $\fa^{-1}\fq/\fq$.
The ordered basis $(19,t-6,t^2+2)$ spans $\fq$ by its index and has positive real determinant $19\,\Im(t)|t_0-t|^2$.
Since $6$ has order nine modulo $19$, the generator with real value below one is $\eps=t^{-9}$.
In the displayed basis take the two rows and three columns
\[
 \begin{array}{ll}
 a_0=(114,-47,22), & b_0=(-38,15,-7),\\
 \alpha=(0,7,15)^{\mathsf t}, & \beta=(0,22,47)^{\mathsf t},\\
 \multicolumn{2}{l}{\gamma=a_0\times b_0=(-1,-38,-76)^{\mathsf t}=-\lambda.}
 \end{array}
\]
Multiplication by $t^9$ gives $b_0(x)=a_0(t^9x)$.
The pairing matrix on $\alpha,\beta$ is the identity and $\det(\alpha,\beta,\gamma)=1$.
For $\delta=\alpha,\beta$, respectively, the quantities
$|\gamma|^2\Im(\delta/\gamma)/\Im t$ are
\[
 -57+57t_0-38/t_0,\qquad -190+209t_0-114/t_0 .
\]
The rational interval above gives the required negative and positive signs.

Set
\[
 P=e^{-2\pi i\alpha/\gamma},\qquad Q=e^{2\pi i\beta/\gamma},\qquad
 W_0=e^{-2\pi i/19}.
\]
The two cones in \eqref{eq:cones} have representatives $l\alpha-m\beta$ and $-m\alpha+l\beta$ for $l>0,\ m\ge0$.
Their factors are $1-P^l Q^m W_0$ and $1-P^m Q^l/W_0$.
Expanding their logarithms in absolutely convergent series gives
\[
 F(P,Q,W_0)=\sum_{j\ge1}
          \frac{(Q/W_0)^j-(PW_0)^j}{j(1-P^j)(1-Q^j)} .
\]
Since $\fa^{-1}\fq=\fq+\Z\gamma/11$, the same calculation in the enlarged lattice replaces $P,Q,W_0$ by their eleventh powers.
Thus the value in \eqref{eq:cones} equals
\[
           \exp\bigl(F(P^{11},Q^{11},W_0^{11})-11F(P,Q,W_0)\bigr).
\]

For $\rho=\max(|P|,|Q|)<1$ the absolute tail after $m$ terms is at most
\[
 \frac{2\rho^{m+1}}{(m+1)(1-\rho)(1-\rho^{m+1})^2},
\]
by bounding the denominators for $j\ge m+1$ and summing a geometric series.
We summed $56\,000$ terms for the eleventh powers and $610\,000$ for the original arguments using 560-bit ball arithmetic.
The respective tails are below $10^{-119}$ and $1.36\cdot10^{-118}$.
The resulting squared modulus lies in
\[
           (0.0260185153577771348155,\ 0.0260185153577771348156).
\]
Its difference from $R^{-5}$ is bounded in modulus by $1.23\cdot10^{-118}$.
The complex product differs from $y^{-5}$ by less than $4.29\cdot10^{-118}$.
The first comparison checks an exact identity already proved by the class number formula.
The second is only a bound and leaves the proposed equality of complex numbers open.